\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[round,authoryear]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The exact coverage price of extended justified representation},
  pdfauthor={Yiheng Fang}
}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\cov}{cov}
\newcommand{\Eplus}{\ensuremath{\mathrm{EJR}^{+}}}
\newcommand{\Rep}{\mathcal R}
\newcommand{\Axiom}{\mathcal A}
\newcommand{\diff}{\mathbin{\setminus}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\Exp}{\mathbb E}
\title{The exact coverage price of\\ extended justified representation}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Coverage in an approval election counts the voters who approve at least
one committee member. A cohesive group may be entitled to several seats
even though its first seat already covers the entire group. We determine
the largest possible cost of these additional seats for every committee
size \(k\ge 2\). The best committee satisfying extended justified
representation (EJR) covers at least
\(1-\lfloor (k-1)^2/4\rfloor/[k(k-1)]\) times the maximum possible
number of voters. The same guarantee holds under the stronger axiom
\Eplus{}, and a single party-list election for each \(k\) attains both
bounds. The proof uses unspent voter budgets to identify a candidate
whose removal frees a seat while preserving enough coverage. A sampling
argument then restores proportionality at the higher representation
levels while leaving seats available for exchanges at level one.
\end{abstract}


\section{Introduction}

A committee can give many voters a voice by including one representative
of each of several constituencies. If the constituencies differ in size,
a large one may have a claim to several seats. Granting it a second seat
can leave a small constituency entirely without representation. How
much coverage can be lost when we require the committee to respect
such claims?

We study this question for approval ballots. Coverage counts each voter
once, as soon as the committee includes a candidate the voter approves.
Extended justified representation (EJR), introduced by
\citet{aziz2017}, gives a group of voters a claim that depends on both
its size and the number of candidates its members commonly approve.
The stronger axiom \Eplus{} of \citet{brill2023} can give a group a
claim even when its members agree on only one omitted candidate. For
each axiom we compare the highest coverage attainable subject to the
axiom with the unconstrained optimum in the same election.

\citet[Theorem~3.6]{elkind2024} showed that EJR permits at least
three quarters of optimal coverage and that this constant is tight
as the committee size grows. \citet[Lemma~11 and Corollaries~12
and~13]{brill2024} extended the coverage argument to a class of
partial committees and obtained the same guarantee for \Eplus{}.
\citet[Corollary~11]{baychkov2026} also obtains the three-quarters
guarantee for the coverage completion of committees satisfying a
deletion stability condition. We use the numbering of the full
versions listed in the bibliography for the two papers by Brill and
Peters and for \citet{lackner2020}.

Our result gives the exact guarantee for every committee size. It is
the same for EJR and \Eplus{}. For every positive integer \(m\), the
guarantee at both \(k=2m+1\) and \(k=2m+2\) is
\[
  \frac34+\frac{1}{4(2m+1)}.
\]
At \(k=2\) there is no loss. Thus committees of sizes three and four
can retain five sixths of optimal coverage, and those of sizes five
and six can retain four fifths. The worst case already occurs when
any two approval sets are identical or disjoint.

\paragraph{Why the finite bound requires an additional step.}
Suppose \(s\) selected candidates cover a fraction \(\rho\ge s/k\)
of optimal coverage. The usual averaging argument gives a completion
with coverage ratio at least
\begin{equation}\label{eq:old}
  \rho+(1-\rho)\frac{k-s}{k}
  \ \ge\ 1-\frac{s(k-s)}{k^2}.
\end{equation}
Even accounting for integrality, the right side of \eqref{eq:old}
can be as low as \(1-\lfloor k^2/4\rfloor/k^2\). In the worst examples,
a group that requires \(s\) seats also receives \emph{one} seat in a committee
maximizing coverage. Only \(s-1\) seats displace representatives of
other groups. Accounting for that first seat changes the loss bound
from \(s(k-s)/k^2\) to \((s-1)(k-s)/[k(k-1)]\).

For general approval sets, two committees need not share a candidate.
We start with the Greedy Justified Candidate
Rule of \citet[Algorithm~3 and Proposition~7]{brill2023}, stopping
before level one. In a putative counterexample, a longest greedy
sequence and an optimal coverage committee must be disjoint.
We show that one candidate can then be removed from a suitably chosen
sequence of length \(t\) while retaining at least \(t/k\) of optimal
coverage. Removal may expose several claims to representation. By
tracking how much of each voter's budget remains, we reduce all the
claims above level one to a requirement on a single set of voters.
We sample \(k-t+1\) members of an optimal committee in a way that
meets this requirement with a smaller subset of the sample. The other
seats can then be used to address level-one claims.

\section{Model and exact guarantee}\label{sec:model}

An approval election consists of a finite set \(N\) of \(n>0\) voters,
a finite candidate set \(C\), and approval sets \(A_i\subseteq C\)
for \(i\in N\). Fix an integer \(2\le k\le |C|\). A committee is a
\(k\)-element subset of \(C\). For any \(S\subseteq C\), let
\[
  r_i(S)=|A_i\cap S|,\qquad
  \Rep(S)=\{i\in N:r_i(S)>0\},\qquad
  \cov(S)=|\Rep(S)|.
\]
We say that \(S\) covers the voters in \(\Rep(S)\). All levels
\(\ell\) below are integers between \(1\) and \(k\).

\begin{definition}\label{def:axioms}
A committee \(W\) satisfies \emph{extended justified representation}
(EJR) if, for every level \(\ell\) and every \(D\subseteq N\) with
\[
  |D|\ge \ell n/k
  \qquad\text{and}\qquad
  \left|\bigcap_{i\in D}A_i\right|\ge\ell,
\]
some \(i\in D\) has \(r_i(W)\ge\ell\).
It satisfies \emph{\Eplus{}} if, for every level \(\ell\) and every
\(c\in C\diff W\),
\[
  \bigl|\{i\in N:c\in A_i,\ r_i(W)<\ell\}\bigr|<\ell n/k.
\]
\end{definition}

If \(D\) witnesses a failure of EJR, at least one of its commonly
approved candidates is missing from \(W\). That candidate witnesses
a failure of \Eplus{} at the same level. Thus \Eplus{} implies EJR.

Write \(\mathrm{OPT}=\max_{|O|=k}\cov(O)\). For elections \(I\)
with \(\mathrm{OPT}>0\), define the coverage ratio under axiom
\(\Axiom\) by
\[
  R_{\Axiom}(I,k)=
  \frac{\max\{\cov(W): |W|=k,\ W\text{ satisfies }\Axiom\}}
       {\mathrm{OPT}}.
\]
Existence of a feasible committee for both axioms also follows from
Lemmas~\ref{lem:completion} and~\ref{lem:budget} below.

\begin{theorem}\label{thm:main}
For every integer \(k\ge2\), let \(F=\lfloor (k-1)^2/4\rfloor\).
Over all approval elections with positive optimal coverage,
\begin{equation}\label{eq:main}
  \min_I R_{\mathrm{EJR}^{+}}(I,k)
  =\min_I R_{\mathrm{EJR}}(I,k)
  =1-\frac{F}{k(k-1)}
  =
  \begin{cases}
    \dfrac34+\dfrac{1}{4k} & \text{if \(k\) is odd},\\[5pt]
    \dfrac34+\dfrac{1}{4(k-1)} & \text{if \(k\) is even}.
  \end{cases}
\end{equation}
Both minima are attained in the same election for each \(k\).
Equivalently, the coverage price, defined as the maximum reciprocal
of the coverage ratio, is \(k(k-1)/(k(k-1)-F)\) for either axiom.
\end{theorem}

\subsection{Elections attaining the bound}\label{sec:sharp}

For \(k=2\), take two candidates approved by every voter. For \(k\ge3\),
put \(t=\ceil{k/2}\) and \(n=k(k-1)\). There are \(k\) groups of voters.
The first consists of \(t(k-1)\) voters who all approve exactly the same
list of \(t\) candidates. Each of the remaining \(k-1\) groups consists
of \(k-t\) voters who approve only their group's candidate. These
candidates are distinct and outside the list. There are no other
candidates.

One candidate from each group covers everyone. Since \(n/k=k-1\),
the first group meets the EJR threshold at level \(t\). All \(t\)
list candidates must therefore be elected. Taking them and any \(k-t\)
other candidates satisfies \Eplus{}, as each omitted candidate has
only \(k-t<k-1\) supporters. Exactly \(t-1\) small groups are left
uncovered. The number of uncovered voters is
\[
  (t-1)(k-t)=F.
\]
Indeed, for any integer \(1\le s\le k\), the two factors in
\((s-1)(k-s)\) sum to \(k-1\), so their product is at most \(F\).
At \(s=t\) they differ by at most one.

\paragraph{Relation to earlier examples.}
The proof of Theorem~9 in \citet{lackner2020} already gives a sharp
profile for odd \(k\). Of \(2k\) voters, \(k+1\) approve a common list
of length \(k\) and \(k-1\) each approve a distinct outside candidate.
One list member and all outside candidates cover all \(2k\) voters,
so the denominator in the odd case of that proof should be \(2k\)
in place of \(2k-1\). EJR requires at least \((k+1)/2\) list members.
With exactly that many, omitted list candidates have eligible supporters
only above level \((k+1)/2\), where \(k+1\) supporters fall short of
the threshold. Omitted outside candidates each have one supporter,
below quota. This gives the sharp \Eplus{} ratio
\[
  \frac{k+1+(k-1)/2}{2k}=\frac34+\frac{1}{4k}.
\]

For even \(k\), the example in the same proof and in
\citet[Example~A.2]{elkind2024} has \(k\) list voters and \(k\)
voters who each approve a distinct outside candidate. Optimal coverage
is \(2k-1\), and EJR requires \(k/2\) list seats, giving a best ratio
of \(3k/(4k-2)\). Dividing the outside voters' share equally among
\(k-1\) groups, as above, allows full coverage at the optimum and
reduces the ratio by
\[
  \frac{3k}{4k-2}-\left(\frac34+\frac{1}{4(k-1)}\right)
  =\frac{k-2}{4(2k-1)(k-1)}.
\]
It remains to prove the universal lower bound for \Eplus{}.

\section{Greedy selection and the consequences of a shortfall}\label{sec:greedy}

Give each voter mass \(k/n\), and write \(\mu\) for the resulting
measure on \(N\). The electorate has mass \(k\), and one unit of mass
is a quota. Fix an optimal coverage committee \(O\), and put
\[
  v(S)=\mu(\Rep(S)),\qquad M=v(O),\qquad H=k-M.
\]
Thus \(H\) is the mass left uncovered even by \(O\). For a candidate
\(c\) let
\[
  \Delta(c\mid S)=v(S\cup\{c\})-v(S).
\]
We call \(i\) an \emph{eligible supporter} of \(c\) at level \(\ell\)
for \(S\) if \(c\in A_i\) and \(r_i(S)<\ell\). A \emph{violation}
at level \(\ell\) for \(S\) occurs if some \(c\notin S\) has eligible
supporters of mass at least \(\ell\). We call such a candidate a
violator at that level. We use these definitions for partial sets
as well as for committees. The absence of violations at a given
level persists under additions, since the set of omitted candidates
shrinks and the representation counts can only increase.
Call \(S\) \emph{stable above level one} if it has no violations
at levels \(2,\ldots,k\).

\subsection{Completion and voter budgets}

A completion of \(S\) is a committee containing \(S\). The first
part of the next lemma is the coverage bound of
\citet[Lemma~11]{brill2024}. The second part explains why we may stop
the greedy selection before level one.

\begin{lemma}\label{lem:completion}
Let \(|S|=s\le k\), and let \(W\) be a maximum-coverage completion of
\(S\). Then
\[
   M-v(W)\le \frac{s}{k}\bigl(M-v(S)\bigr).
\]
If \(S\) is stable above level one and \(v(S)\ge s\), then \(W\)
satisfies \Eplus{}.
\end{lemma}

\begin{proof}
Add a uniformly random \((k-s)\)-subset of \(O\) to \(S\), filling
any remaining seats arbitrarily. Each voter in
\(\Rep(O)\diff\Rep(S)\) approves at least one member of \(O\) and
is covered with probability at least \((k-s)/k\). This voter set has
mass at least \(M-v(S)\). The best completion achieves at least the
expected coverage, proving the inequality.

Under the additional hypotheses, only level one can fail at \(W\).
A violation would give a candidate \(c\notin W\) with
\(\Delta(c\mid W)\ge1\). If \(s=k\), then \(v(S)\ge k\) rules this
out. Otherwise, for each \(x\in W\diff S\), consider the voters who
approve \(x\) and no other member of \(W\). These exclusive voter
sets are disjoint and have total mass at most
\[
  v(W)-v(S)\le k-1-v(S)<k-s.
\]
Some \(x\) has exclusive mass less than one. Replacing it by \(c\)
increases coverage while keeping \(S\), a contradiction.
\end{proof}

Starting from the empty set, choose any violator at the highest level
with a violation, as long as that level is at least two. Stop as soon
as the set is stable above level one. We call a completed sequence
of choices a \emph{greedy path} and record its levels. This is the
part of the Greedy Justified Candidate Rule that treats levels \(k\)
through two. Its levels are nonincreasing by monotonicity.

We refine the accounting in \citet[Proposition~7]{brill2023} by
charging exactly the mass needed to witness each violation. For this
accounting only, we may split a voter's mass into parts, each with
the same approvals. Give each unit of mass a budget of one. At a
step of level \(h\), choose exactly \(h\) units of eligible supporters
of the selected candidate and charge each unit \(1/h\).

\begin{lemma}\label{lem:budget}
Every greedy prefix \(S\) of length \(s\) covers at least \(s\)
units of mass. The unspent budget on \(\Rep(S)\) is \(v(S)-s\).
If all steps of the prefix have level at least \(h\), each unit with
\(j\) representatives in \(S\) retains at least \(1-j/h\). In
particular, every greedy path has length at most \(k\).
\end{lemma}

\begin{proof}
At a step of level \(h\), a charged unit has at most \(h-1\) earlier
representatives. It could have paid at most \(1/h\) for each, since
all earlier levels were at least \(h\). Its cumulative payment is
therefore at most one. Each step costs exactly one, paid entirely by
voters covered by the prefix. This gives the budget identity and
\(s\le v(S)\le k\). The bound for \(j\) representatives follows by
summing the maximum possible payment for each of them.
\end{proof}

\subsection{Necessary inequalities in a counterexample}

For the rest of the lower-bound proof, suppose that \(M>0\) and that
every \Eplus{} committee covers strictly less than \(M-B\), where
\[
   L=\frac{F}{k-1},\qquad B=\frac{ML}{k}.
\]
For \(1\le s\le k\) define
\[
   g_s=1-\frac{L}{s},\qquad
   E_s=kg_s-s=k-s-\frac{kL}{s}.
\]

\begin{lemma}\label{lem:short}
If \(S\) is stable above level one, \(|S|=s\le k\), and \(v(S)\ge s\),
then \(s>L\), \(g_s>0\), and
\begin{equation}\label{eq:short}
   0\le v(S)-s < E_s-Hg_s.
\end{equation}
In particular \(E_s>0\).
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:completion} the best completion satisfies \Eplus{},
so the counterexample assumption implies
\(s(M-v(S))>kB=ML\). Since \(M>0\) and \(v(S)\ge0\), this forces
\(s>L\). Hence \(v(S)<Mg_s=(k-H)g_s\), as claimed.
\end{proof}

We collect the arithmetic properties of \(E_s\) used in the proof.
Their derivation is given in Appendix~\ref{app:arithmetic}.

\begin{lemma}\label{lem:arithmetic}
For \(1\le s\le k\), we have \(E_s\le(k-s)/(k-1)\).
For \(s\ge2\), we also have \(E_s\le1/2\), except when \(k=2s\),
in which case \(E_s=s/(2s-1)\le2/3\).
If \(2\le s<k\) and \(E_s>0\), then
\begin{equation}\label{eq:window}
   (k-2s)^2\le k,\qquad 2g_s\ge \frac{k-s}{k-1}.
\end{equation}
In the same range, writing \(D_s=\max\{0,E_{s+1}\}\), we have
\begin{equation}\label{eq:adjacent}
  E_s+D_s\le1\quad\text{for all \(k\)},\qquad
  3E_s+D_s\le2\quad\text{for \(k\ge5\)}.
\end{equation}
\end{lemma}

Every greedy path satisfies Lemma~\ref{lem:short} at termination.
It cannot have length zero or \(k\), since \(s>L\ge0\) and
\(E_k\le0\). A path of length one would cover at least two units,
contradicting \eqref{eq:short} since \(E_1\le1\). This already rules
out a counterexample for \(k=2\). Let \(t\) be the maximum length of
a greedy path, so \(2\le t<k\). Throughout the proof write
\begin{equation}\label{eq:parameters}
   q=k-t,\qquad p=\frac{q}{k-1},\qquad
   E=E_t,\qquad D=\max\{0,E_{t+1}\}.
\end{equation}
For a longest path with candidate set \(G\), define \(e=v(G)-t\).
Thus \(e\) is its unspent budget on covered voters and may depend on
the chosen path. In particular,
\begin{align}
   0\le e &< E-Hg_t,\qquad E\le p,\qquad 2g_t\ge p,
   \label{eq:slack}\\
   E+D&\le1\quad\text{for all \(k\)},\qquad
   3E+D\le2\quad\text{for \(k\ge5\)}.
   \label{eq:pair}
\end{align}

\begin{lemma}\label{lem:longest}
For every longest path, \(G\cap O=\varnothing\), and every
\(c\notin G\) satisfies
\begin{equation}\label{eq:outside}
   \Delta(c\mid G)<1+D-e.
\end{equation}
\end{lemma}

\begin{proof}
The following numerical estimate will also be used after a deletion.
Since \(M\le k\), we have \(M-t\le Mq/k\). Therefore
\begin{equation}\label{eq:target}
    (1-p)(M-t)
    \le \frac{(t-1)q}{k-1}\frac{M}{k}
    \le B,
\end{equation}
where the last step uses \((t-1)(k-t)\le F\).

If \(x\in G\cap O\), add a uniform \(q\)-subset of \(O\diff\{x\}\)
to \(G\) and fill any remaining seats. Every voter in
\(\Rep(O)\diff\Rep(G)\) approves a candidate still in the sampling
pool, so is reached with probability at least \(p\). The expected
shortfall from \(M\) is at most \((1-p)(M-v(G))\le B\) by
\eqref{eq:target}. Lemma~\ref{lem:completion} now gives an \Eplus{}
completion attaining the target, a contradiction.

If \eqref{eq:outside} fails, the set \(G\cup\{c\}\) is stable above
level one and covers at least \(t+1+D\). Applying \eqref{eq:short}
at \(s=t+1\) would give \(D<E_{t+1}\), which is impossible.
\end{proof}

\section{Completing a committee after one deletion}\label{sec:sample}

Removing a member of \(G\) leaves \(q+1\) seats. By \eqref{eq:target},
it suffices for coverage to reach each still unrepresented voter
covered by \(O\) with probability at least \(p=q/(k-1)\), provided
the remaining candidates cover at least \(t\) units. We use one seat
for the member of \(O\) assigned the most mass in a specified voter
set \(T\), and distribute the remaining
\(q\) seats over the other \(k-1\) candidates. The dependence among
these choices will ensure that even a truncated sample reaches enough
of \(T\).

\begin{lemma}\label{lem:sample}
Let \(G\) be the set of a longest path and \(P\subset G\) satisfy
\(|P|=t-1\) and \(v(P)\ge t\). Put \(f=p/(1+p)\).
Suppose there is a set \(T\) of voters of mass \(a\) such that, for
every \(Q\subseteq O\) with \(|Q|\le q+1\),
\begin{equation}\label{eq:reach}
  \mu(T\cap\Rep(Q))\ge f(a-H)
  \quad\Longrightarrow\quad
  P\cup Q\text{ is stable above level one}.
\end{equation}
Then there is an \Eplus{} committee of coverage at least \(M-B\)
in mass units, contradicting the counterexample assumption.
\end{lemma}

\begin{proof}
\emph{Choosing a sample with high coverage.}
Assign each voter in \(T\cap\Rep(O)\) to one approved candidate in
\(O\). Order \(O\) by nonincreasing assigned mass
\(w_1\ge\cdots\ge w_k\). Since the mass outside \(\Rep(O)\) is \(H\),
\(\sum_j w_j\ge a-H\).

Select the first candidate. Draw \(U\) uniformly from \([0,1)\) and
for each \(j=2,\ldots,k\) select candidate \(j\) if
\[
  \floor{(j-1)p+U}-\floor{(j-2)p+U}=1.
\]
These differences are zero or one and sum to \((k-1)p=q\) by
telescoping. Each has expectation \(p\), since
\(\Exp\floor{x+U}=x\) for every real \(x\).
Thus the sample has size \(q+1\), and every member of \(O\) has
inclusion probability at least \(p\). By Lemma~\ref{lem:longest}
the sample and \(P\) are disjoint, so together they form a committee.
Every voter in \(\Rep(O)\diff\Rep(P)\) is reached with probability
at least \(p\). The expected shortfall is at most
\[
   (1-p)(M-v(P))\le(1-p)(M-t)\le B
\]
by \eqref{eq:target}. Fix a realization with coverage at least \(M-B\).

\emph{Securing the higher levels with part of the sample.}
Retain the first \(m=\ceil{kf}\) selected candidates in the order
above, and denote their set by \(Q\). Since
\(kf=kq/(k-1+q)\le q\), at least one sampled candidate is left over.
Among the first \(j\) positions in the ordering, the original sample
has size
\[
  1+\floor{(j-1)p+U}\ge\max\{1,(j-1)p\}\ge fj.
\]
For the last inequality, use \(1\) when \(j\le1+1/p\) and
\((j-1)p\) otherwise. Truncation preserves this lower bound, since
\(m\ge fj\). If \(n_j\) counts the retained candidates in the first
\(j\) positions, summation by parts with \(w_{k+1}=0\) gives
\[
  \sum_{j=1}^k n_j(w_j-w_{j+1})
  \ \ge\ f\sum_{j=1}^k j(w_j-w_{j+1})
  \ =\ f\sum_{j=1}^k w_j
  \ \ge\ f(a-H).
\]
The left side is the mass assigned to \(Q\), hence a lower bound
on \(\mu(T\cap\Rep(Q))\). By \eqref{eq:reach}, \(P\cup Q\) is
stable above level one.

\emph{Handling level one.}
Keep \(P\cup Q\) fixed and choose a maximum-coverage completion \(W\).
There are \(b=q+1-m\ge1\) free seats. The original realization was
feasible, so \(v(W)\ge M-B\). If \(W\) fails \Eplus{}, some
\(c\notin W\) has \(\Delta(c\mid W)\ge1\). Every member of
\(Y=W\diff(P\cup Q)\) must have exclusive mass at least one in \(W\),
since otherwise exchanging that member for \(c\) would improve coverage.

The \(b\) exclusive voter sets and the uncovered supporters of \(c\)
are disjoint and lie outside \(\Rep(P)\). Consequently
\[
   v(G\cup Y\cup\{c\})\ge v(P)+b+1\ge t+b+1.
\]
Counting from \(P\) allows any of these voter sets to overlap the
voters covered by the deleted member of \(G\). Put
\(s=t+b+1=k+2-m\). If \(s>k\), the displayed bound exceeds the
electorate's mass. Otherwise \(G\cup Y\cup\{c\}\) has at most \(s\)
members. Enlarge it to size \(s\) if necessary. It contains \(G\),
so it is stable above level one, and \eqref{eq:short} forces \(E_s>0\).

To exclude this, put \(z=\sqrt{k}\). By \eqref{eq:window} at \(t\),
\(q\le(k+\sqrt{k})/2\), whence \(p\le z/[2(z-1)]\). It follows that
\[
  m-2< kf-1\le \frac{z^3}{3z-2}-1\le\frac{k-\sqrt{k}}2.
\]
After clearing denominators the last inequality is
\((z-1)(z-2)^2\ge0\). Thus \(s>(k+\sqrt{k})/2\), contradicting
\eqref{eq:window} at \(s\). This excludes a level-one violation.
\end{proof}

We will use the lemma when violations above level one are possible
at just one level \(h\). A voter with exactly \(h-1\) representatives
ceases to be eligible at level \(h\) as soon as one more approved
candidate is added. This observation gives the following criterion.

\begin{lemma}\label{lem:criterion}
Let \(G,P\) satisfy the size and coverage hypotheses of
Lemma~\ref{lem:sample}. Suppose all violations above level one at \(P\)
are at level \(h\). Fix \(Z\subseteq N\) and let
\[
  a=\mu\{i\in Z:r_i(P)=h-1\},\qquad
  b=\mu\{i\in Z:r_i(P)<h-1\}.
\]
Suppose each level-\(h\) violator at \(P\) has eligible mass at most
\(u\) outside \(Z\). Then a contradiction follows if
\begin{equation}\label{eq:test}
   a+(1+p)(b+u)+pH<h(1+p).
\end{equation}
\end{lemma}

\begin{proof}
Use \(T=\{i\in Z:r_i(P)=h-1\}\) in Lemma~\ref{lem:sample}.
If \(Q\) reaches at least \(f(a-H)\) of this mass, every level-\(h\)
violator that remains unelected has eligible mass at most
\[
   a+b+u-f(a-H)
   =\frac{a+(1+p)(b+u)+pH}{1+p}<h.
\]
No new violation can arise through additions. This proves
\eqref{eq:reach}.
\end{proof}

\section{Deleting a candidate at the final level}\label{sec:last}

The \emph{final run} of a nonempty greedy sequence consists of the
maximal suffix of steps at its last level. Deleting any one step in
this run leaves a valid greedy prefix in the original order. Indeed,
each later step still has all its original eligible supporters, as
its preceding set has shrunk. No level higher than that of the run
can intervene, since all such levels were already free of violations
at the start of the run. This reasoning applies also to the final run
of a prefix.

In this section suppose some longest path admits a deletion from its
final run that leaves coverage at least \(t\). Among all longest paths
admitting such a deletion, choose one maximizing \(v(G)\). Write \(h\)
for its final level. For a candidate \(x\) in the run, let
\[
   P_x=G\diff\{x\},\qquad d_x=v(G)-v(P_x).
\]
The required coverage condition is \(d_x\le e\). When \(h=3\) we
will need to control the mass that could become eligible at level two.

\begin{lemma}\label{lem:three}
If \(h=3\), one can choose \(x\) in the final run with
\[
  d_x\le e,\qquad
  R_x:=\mu\{i\in\Rep(G):r_i(P_x)\le1\}\le1+e-D.
\]
\end{lemma}

\begin{proof}
Let \(s_1,s_2\) be the masses with one and two representatives in
\(G\), respectively. Lemma~\ref{lem:budget} gives \(2s_1+s_2\le3e\).
The quantity \(R_x\) counts all of \(s_1\) and those voters in
\(s_2\) who approve \(x\). We have \(t\ge h\), because the first
step covers at least \(h\) and \(v(G)=t+e<t+1\). Thus \(k\ge4\).
The inequality \(3E+D\le2\) holds here even if \(k=4\), since then
\(t=3\), \(E=1/9\), and \(D=0\).

Suppose first that the run has at most two steps. The three units
charged at the actual last step have at most three representatives
in \(G\). A charged unit with three representatives paid at most
\(2/3+1/4\), as at most two selected candidates were chosen at
level three. Every unit with at most two representatives in
\(\Rep(G)\) retains at least \(1/3\), in particular every unit
counted by \(R_x\). At least \(3-R_x\) of the charged mass lies
outside this latter set and retains at least \(1/12\) per unit.
Consequently
\[
    e\ge \frac{R_x}{3}+\frac{3-R_x}{12},
    \qquad R_x\le4e-1<1+e-D,
\]
where the strict inequality uses \(3e+D<2\). We may choose any
\(x\) with \(d_x\le e\).

If the run has at least three steps, consider any three of them.
The sum of their \(R_x\)'s is at most \(3s_1+2s_2\le6e\), since
a voter with two representatives can lose one in at most two of
the deletions. If all three satisfy \(d_x\le e\), one has
\(R_x\le2e\). Otherwise only one can have \(d_x>e\), since the
exclusive masses are disjoint and \(s_1\le3e/2\). In that event
\(s_1>e\), so each of the other two has
\(R_x\le s_1+s_2\le3e-s_1<2e\). Finally \(2e<1+e-D\) by
\eqref{eq:pair}.
\end{proof}

Choose \(x\) as in Lemma~\ref{lem:three} when \(h=3\), and otherwise
choose any \(x\) in the final run with \(d_x\le e\). Write \(P=P_x\)
and \(d=d_x\). Then \(P\) is a greedy prefix with
\[
  v(P)=t+e-d\ge t,\qquad v(P)-|P|=1+e-d.
\]
It cannot be stable above level one, since \eqref{eq:short} would
require \(1+e-d<E_{t-1}\le1\). Let \(j\) be its highest violating
level above one. We have \(j\le h\) by the absence of higher
violations at the start of the final run.

For each level-\(j\) violator \(c\) at \(P\),
\begin{equation}\label{eq:jbound}
  \Delta(c\mid P)\le d.
\end{equation}
Indeed, appending \(c\) gives a greedy sequence of length \(t\),
which must stop by maximality of \(t\). Deleting its last step
leaves \(P\), of coverage at least \(t\). Our maximizing choice
of \(G\) therefore gives \(v(P\cup\{c\})\le v(G)\).

\begin{lemma}\label{lem:single}
There is no violation at \(P\) at any level \(2\le\ell<j\).
\end{lemma}

\begin{proof}
Suppose there were such a violation. Every candidate outside \(P\)
has marginal coverage less than \(1+D-e+d\) at \(P\). This follows
from \eqref{eq:outside} and the loss of \(d\) for candidates outside
\(G\), and from \(\Delta(x\mid P)=d\) for the deleted candidate.
For \(r\ge2\) let \(C_r=\mu\{i\in\Rep(P):r_i(P)<r\}\).
The violation at \(\ell\) and \eqref{eq:jbound} at \(j\) give
\begin{equation}\label{eq:low}
    C_\ell>\ell-1-D+e-d,\qquad C_j\ge j-d.
\end{equation}
When \(h=2\) there is no such \(\ell\). When \(h=3\), we must
have \(\ell=2\), but \(C_2=R_x-d\le1+e-D-d\) by
Lemma~\ref{lem:three}, contrary to \eqref{eq:low}.

Now let \(h\ge4\). First suppose \(j\ge4\). All prefix levels
are at least \(j\). Each unit counted in \(C_j\) retains at least
\(1/j\), and those counted in \(C_\ell\) retain at least
\((j-\ell)/j\) more. Lemma~\ref{lem:budget} and \eqref{eq:low}
imply
\begin{align*}
 j(1+e-d)&\ge C_j+(j-\ell)C_\ell\\
          &>j-d+(j-\ell)(\ell-1-D+e-d).
\end{align*}
Rearranging gives
\begin{equation}\label{eq:lowerimpossible}
  (j-\ell)(\ell-1-D)<\ell e-(\ell-1)d.
\end{equation}
If \(\ell=2\), the left side is at least \(2(1-D)>2e\).
If \(\ell\ge3\), we have \(k>t\ge h\ge4\), so
\[
   \ell e+D=3e+D+(\ell-3)e<2+(\ell-3)=\ell-1
\]
by \eqref{eq:pair}. The left side of \eqref{eq:lowerimpossible}
is then at least \(\ell-1-D>\ell e\), again impossible.

The remaining possibility is \(j=3<h\) and \(\ell=2\). Since all
prefix levels are at least four, each unit in \(C_3\) retains at
least \(1/2\), with an additional \(1/4\) for those in \(C_2\).
Consequently
\[
  4(1+e-d)\ge2C_3+C_2>2(3-d)+1-D+e-d.
\]
This gives \(3e+D>3+d\), contradicting \eqref{eq:pair}.
\end{proof}

We can now apply Lemma~\ref{lem:criterion} with \(Z=\Rep(P)\),
level \(j\), and \(u=d\) by \eqref{eq:jbound}. Let \(a\) and \(b\)
be the masses in \(Z\) with exactly \(j-1\) and fewer than \(j-1\)
representatives, respectively. Their remaining budgets imply
\(a+2b\le j(1+e-d)\). Hence
\begin{align*}
 &a+(1+p)(b+d)+pH-j(1+p)\\
 &\qquad\le j(e-p)+pH-(1-p)b-(j-1-p)d\\
 &\qquad<0.
\end{align*}
Indeed \(e<p-Hg_t\) by \eqref{eq:slack} and \(jg_t\ge2g_t\ge p\).
This proves \eqref{eq:test}, excluding the case of a deletion from
the final run.

\section{Keeping the last candidate}\label{sec:earlier}

Assume now that no longest path admits a deletion from its final
run leaving coverage at least \(t\). Each member of that run has
exclusive mass greater than \(e\) in \(G\). Each unit of exclusive
mass retains at least half its budget. Two such members would together
account for more than \(e\) in unspent budget. Thus the last step
is the only step in the final run of every longest path.

Let \(y\) be the last candidate, \(h\) its level, and \(X\) the
preceding set. Choose a longest path maximizing \(v(X)\) and write
\begin{equation}\label{eq:delta}
   v(X)=t-\delta,\qquad \delta>0,\qquad
   d=\Delta(y\mid X)=e+\delta.
\end{equation}

\begin{lemma}\label{lem:exception}
The last step has level two, and
\begin{equation}\label{eq:exception}
   k=2t,\qquad E=p=g_t=\frac{t}{2t-1},\qquad
   e>\frac12,\qquad 0<\delta\le2e-1<\frac13.
\end{equation}
The final run of \(X\) has level three and length at least three.
\end{lemma}

\begin{proof}
All steps before \(y\) had level at least \(h+1\). Of the \(h\)
units charged for \(y\), at least \(h-d\) were previously covered.
Each such unit had at most \(h-1\) representatives in \(X\) and
retains at least
\[
   1-\frac{h-1}{h+1}-\frac1h=\frac{2}{h+1}-\frac1h
\]
after paying for \(y\). Each of the \(d\) newly covered units retains
at least \(1-1/h\). Therefore
\[
   e\ge d\left(1-\frac1h\right)
       +(h-d)\left(\frac2{h+1}-\frac1h\right)
     =\frac{h-1}{h+1}(1+d).
\]
Since \(d>e\), we obtain \(e>(h-1)/2\). Lemma~\ref{lem:arithmetic}
gives \(e<E\le2/3\), so \(h=2\) and \(e>1/2\). The exceptional
value \(E>1/2\) requires \(k=2t\). Substitution gives \(E=p=g_t\),
and \(3e\ge1+d=1+e+\delta\) proves the bounds on \(\delta\).

Let \(A\) and \(B_2\) be the masses with one and two representatives
in \(X\), respectively. The violation for \(y\) has at most \(d\)
eligible mass outside \(\Rep(X)\), and \(X\) has unspent budget
\(1-\delta\) on \(\Rep(X)\). Since all its levels are at least three,
\begin{equation}\label{eq:AB}
   A\ge 2-d,\qquad 2A+B_2\le3(1-\delta).
\end{equation}
In particular \(A\le3/2\). The budget remaining on voters with at
least two representatives in \(X\) is at most
\begin{equation}\label{eq:little}
   1-\delta-\frac{2A}{3}
   \le \frac{2e-1-\delta}{3}<\frac19.
\end{equation}

If all steps of \(X\) had level at least four, then
\(3A/4\le1-\delta\). Together with \(A\ge2-e-\delta\) this gives
\(3e\ge2+\delta\), which is impossible. Thus \(X\) ends at level
three. If there were at most two level-three steps, consider the
three units charged at the last of them. They have at most three
representatives in \(X\). At least \(3-A\ge3/2\) of these units
have two or three representatives, and each retains at least
\(1-2/3-1/4=1/12\). Their remaining budget is at least \(1/8\),
contradicting \eqref{eq:little}.
\end{proof}

\subsection{Deletion at level three}

Continue to use \(A,B_2\) from \eqref{eq:AB}. Among the candidates
in the final run of \(X\), choose \(x\) of minimum exclusive mass
\(u\) in \(X\). Their exclusive voter sets are disjoint subsets of
the singly represented voters, so \(u\le A/3\le1/2\). Put
\[
   V=X\diff\{x\},\qquad P=V\cup\{y\}=G\diff\{x\}.
\]
Deleting \(x\) from \(G\) loses at most \(u\), so
\(v(P)\ge t+e-u\ge t\). Also \(t\ge4\) by Lemma~\ref{lem:exception}.

The set \(V\) is a greedy prefix of length \(t-2\) with no violation
above level three. For every level-three violator \(c\) at \(V\),
\begin{equation}\label{eq:Voutside}
    \Delta(c\mid V)\le u.
\end{equation}
Otherwise appending \(c\) would give a prefix of length \(t-1\) with
coverage greater than \(v(V)+u=t-\delta\). Its excess coverage over
its size would exceed \(1-\delta>2/3\ge E_{t-1}\), precluding
termination by \eqref{eq:short}. Continuing the sequence must then
produce a longest path with higher penultimate coverage than \(v(X)\),
contrary to our choice.

\begin{lemma}\label{lem:leveltwo}
There is no violation at level two at \(P\).
\end{lemma}

\begin{proof}
Among the \(A\) units singly represented in \(X\), at least \(2-d\)
approve \(y\). At most \(u\) of these lose their representative
when \(x\) is deleted. Thus at most \(A-(2-d)+u\) of the \(A\)
units can have fewer than two representatives in \(P\). Of the other
voters covered by \(X\), only those counted by \(B_2\) can fall below
two. There are also \(d\) units in \(\Rep(G)\diff\Rep(X)\).

For any \(c\notin P\), its supporters outside \(\Rep(G)\) have mass
less than \(1+D-e\) by \eqref{eq:outside} if \(c\notin G\), and
zero if \(c=x\). Hence its eligible mass at level two is strictly
less than
\begin{align*}
  A-(2-d)+u+B_2+d+1+D-e
   &\le 2-A+u+e-\delta+D\\
   &\le \frac23+\frac{5e}{3}-\frac{\delta}{3}+D\\
   &<2.
\end{align*}
The first inequality uses \eqref{eq:AB} and \(d=e+\delta\).
The second uses \(u\le A/3\) and \(A\ge2-e-\delta\).
For the last, \(k=2t\ge8\) gives \(3e+D<2\) by \eqref{eq:pair},
and \(e>1/2\).
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Only level three can still fail at \(P\). Any such violator was
already a level-three violator at \(V\), so by \eqref{eq:Voutside}
its eligible mass outside \(Z=\Rep(V)\) is at most \(u\).
We check \eqref{eq:test} for this \(Z\).

Let \(A',B'\) be the masses with one and two representatives in
\(V\), respectively. Since \(v(V)=t-\delta-u\) and \(|V|=t-2\),
Lemma~\ref{lem:budget} gives
\[
  2A'+B'\le3(2-\delta-u).
\]
Put \(R=2-d-u\). At least \(2-d\) units singly represented in
\(X\) approve \(y\), and at most \(u\) of these lose their sole
representative in passing to \(V\). Thus \(A'\ge R\), and at least
\(R\) of the singly represented mass in \(V\) gains a second
representative when \(y\) is added.

Let \(a\) be the mass of voters in \(Z\) with exactly two
representatives in \(P\), and \(b\) the mass with fewer than two. Then
\(a+b\le A'+B'\) and \(b\le A'-R\). It follows that
\begin{align*}
 a+(1+p)(b+u)+pH
   &\le A'+B'+p(A'-R)+(1+p)u+pH\\
   &\le 6-3\delta-3u-(1-p)A'-pR+(1+p)u+pH\\
   &\le 4+e-2\delta-(1-p)u+pH\\
   &<4+p<3(1+p).
\end{align*}
For the third line use \(1-p\ge0\) and \(A'\ge R=2-e-\delta-u\).
The strict inequalities follow from \(e+pH<p\) by
\eqref{eq:slack} and \eqref{eq:exception}, and from
\(p=t/(2t-1)>1/2\). This verifies \eqref{eq:test}. Since \(P\)
has \(t-1\) members and covers at least \(t\), Lemma~\ref{lem:criterion}
gives the final contradiction.

The two deletion cases exhaust all longest paths. We have proved
the lower bound for \Eplus{}, hence also for EJR. The elections in
Section~\ref{sec:sharp} attain equality under both axioms.
\end{proof}

\section{Discussion}\label{sec:discussion}

The equality in \eqref{eq:main} concerns worst cases. In a particular
election, strengthening EJR to \Eplus{} can reduce the best attainable
coverage. To see this, take \(k=3\) and nine voters with the following
ballots.
\[
  \begin{array}{c|ccccc}
    \text{Approval set}&\{a,c\}&\{b,c\}&\{a\}&\{b\}&\{z\}\\ \hline
    \text{Number of voters}&3&3&1&1&1
  \end{array}
\]
The three singleton ballots force the unique committee covering
everyone to be \(\{a,b,z\}\). It satisfies EJR, since no six voters
agree on two candidates. Yet the six supporters of \(c\) each have
only one representative, so \(c\) witnesses a level-two violation
of \Eplus{}. The committee \(\{a,c,z\}\) covers eight voters and
satisfies \Eplus{}. Its only omitted candidate \(b\) has just one
uncovered supporter and only four supporters in total. Thus the
two ratios in this election are \(1\) and \(8/9\).

By contrast, the elections in Section~\ref{sec:sharp} attain both
minima even though the unrestricted optimum covers everyone and
approval sets are pairwise identical or disjoint. The exact guarantee
therefore persists on this restricted domain. It also holds for
every axiom implied by \Eplus{} that in turn implies EJR, since its
best feasible coverage lies between the two optima in each election.

\appendix
\section{Numerical bounds for the excess coverage}\label{app:arithmetic}

\begin{proof}[Proof of Lemma~\ref{lem:arithmetic}]
Since \(F\ge k(k-2)/4\) and \(s(k-s)\le k^2/4\), we have
\((k-2)s(k-s)\le kF\). Rearranging yields
\(E_s\le(k-s)/(k-1)\).

\paragraph{The midpoint and adjacent values.}
Put \(z=s-k/2\). Direct substitution gives
\[
  s(E_s-1/2)=-z(z+1/2)+
  \begin{cases}
     0 & \text{if \(k\) is odd},\\
     k/[4(k-1)] & \text{if \(k\) is even}.
  \end{cases}
\]
For odd \(k\), \(z\) is a half-integer and \(z(z+1/2)\ge0\).
For even \(k\) and nonzero integral \(z\), the product is at least
\(1/2\). The exception \(k=2s\) gives \(E_s=s/(2s-1)\), at most
\(2/3\) for \(s\ge2\).

If neither \(s\) nor \(s+1\) is the midpoint of an even \(k\),
the two bounds in \eqref{eq:adjacent} follow immediately. For
\(k=2m\ge4\), the three relevant values are
\[
  E_{m-1}=\frac{m-1}{2m-1},\qquad
  E_m=\frac{m}{2m-1},\qquad
  E_{m+1}=\frac{(m-1)^2}{(2m-1)(m+1)}.
\]
The first two sum to one, and the last two sum to at most one.
Also \(3E_{m-1}+E_m=1+2E_{m-1}\le2\), while
\[
  2-3E_m-E_{m+1}=\frac{m-3}{(2m-1)(m+1)}\ge0
  \qquad(m\ge3).
\]
This proves \eqref{eq:adjacent}.

\paragraph{The range of \(s\).}
Let \(2\le s<k\) and \(E_s>0\). Then \(s(k-s)>kL\), so
\[
  (k-2s)^2<k^2-4kL=
  \begin{cases}
    k & \text{if \(k\) is odd},\\
    k+1+1/(k-1) & \text{if \(k\) is even}.
  \end{cases}
\]
For even \(k\ge4\) the square is even and the right side is less
than \(k+2\). This gives \((k-2s)^2\le k\) in both cases.

\paragraph{The lower bound on \(2g_s\).}
For \(k\ge12\) write \(w=\sqrt{k}\). The range just established gives
\[
   2g_s=\frac{2(s+E_s)}{k}>\frac{2s}{k}\ge1-\frac1w,
   \qquad
   \frac{k-s}{k-1}\le\frac{w}{2(w-1)}.
\]
The desired comparison follows from \(w^2-4w+2\ge0\) for
\(w\ge\sqrt{12}\). For smaller \(k\), we have
\[
  s(k-1)\left(2g_s-\frac{k-s}{k-1}\right)
   =s(k+s-2)-2F,
\]
which increases with \(s\). The table gives the least integer
\(s_0\ge2\) satisfying \(s_0(k-s_0)>kL\) and the value of the
right side there.
\[
 \begin{array}{c|rrrrrrrrr}
   k&3&4&5&6&7&8&9&10&11\\ \hline
   s_0&2&2&2&2&3&3&4&4&4\\
   s_0(k+s_0-2)-2F&4&4&2&0&6&3&12&8&2
 \end{array}
\]
All values are nonnegative, completing the proof.
\end{proof}

\bibliographystyle{plainnat}
\bibliography{refs}
\end{document}